\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\HH}{H_{\mathrm{heavy}}}
\newcommand{\HL}{H_{\mathrm{light}}}
\DeclareMathOperator{\Var}{Var}

\title{A linear gap between the chromatic and fractional chromatic indices of uniform multihypergraphs}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{14 December 2026}
\hypersetup{
  pdftitle={A linear gap between the chromatic and fractional chromatic indices of uniform multihypergraphs},
  pdfauthor={Qian Peng and Peiwei Wu}
}

\begin{document}
\maketitle

\begin{abstract}
For all integers \(D\ge3\) and \(1\le u\le D\) we construct a
\(D\)-regular tripartite multihypergraph of triples with maximum
pair codegree and maximum multiplicity both equal to \(u\).
Its edges admit a double cover by \(2D\) perfect matchings, yet every
edge coloring uses at least \(D+cu\) colors for an absolute \(c>0\).
Taking \(u=D\) disproves Kahn's conjecture that the ordinary and
fractional chromatic indices are asymptotic at fixed uniformity.
On replacing every edge by \(b\) copies, the chromatic index is
\(bD\) for even \(b\) and at least \(bD+cu\) for odd \(b\).
For each \(\varepsilon>0\) a linear gap is possible on
\(\exp(O_\varepsilon(D^\varepsilon))\) vertices.

In an auxiliary triple system we assign each matching a coordinate.
The number of edges it uses in Petersen graphs belonging to other
coordinates is bounded by a constant times the number of designated
vertices it misses. We also obtain an ordinary excess of order at
least \(\sqrt D\) when all multiplicities are at least \(D/8\), and
a sharp list excess of order \(\sqrt b\) above \(2b\) for blow-ups
of cubic bipartite expanders on \(O(b)\) vertices by \(b\)-cliques.
\end{abstract}

\section{Introduction}

Suppose that a random matching of a hypergraph of maximum degree \(D\)
contains each edge with probability \(1/D\). How many matchings are
needed to partition the edges? At every vertex of degree \(D\) the
random matching covers the vertex with probability one. We will use
these simultaneous equalities to prescribe the structure of a matching
so tightly that even a partition into slightly more than \(D\)
matchings is impossible.

All multihypergraphs are finite. A \emph{support} is
a distinct set occurring as an edge, and a \emph{job} is one labeled
copy of a support. We call \(H\) simple if each support occurs once
and linear if any two distinct jobs meet in at most one point.
A matching consists of jobs with pairwise disjoint
supports. Write \(d_H(S)\) for the number of jobs containing \(S\),
\(C_j=\max_{|S|=j}d_H(S)\), with empty maxima zero, and
\(D=\Delta(H)=C_1\). All edges here are nonempty. For a positive
integer \(b\), write \(bH\) for the result of replacing every job
by \(b\) labeled copies.
The fractional chromatic index is
\[
 F=\chi'_f(H)=\min\left\{\sum_{L}\lambda_L \ \middle|\
 \lambda_L\ge0,\quad \sum_{L\ni e}\lambda_L=1
 \ \text{for every job }e\right\},
\]
where \(L\) ranges over matchings. One can remove any excess coverage
of \(e\) by transferring weight from \(L\) to \(L\setminus\{e\}\).
Thus the usual covering formulation gives the same minimum.

The chromatic index \(\chi'(H)\) is the least number of matchings
partitioning the jobs. The list chromatic index \(\chi'_\ell(H)\)
is the least integer \(a\) such that every assignment of a list of
\(a\) colors to each job admits a proper edge coloring from the lists.
A matching meets a point at most once, and all lists may be identical.
Consequently
\[
 D\le F\le\chi'(H)\le\chi'_\ell(H).
\]
Kahn~\cite[Conjecture~1.2]{k00}, tracing the question to~\cite{k94},
asked whether, for every fixed \(k\), on \(k\)-uniform hypergraphs
with repeated edges allowed,
\begin{equation}\label{eq:conj}
 \chi'_\ell(H)\sim\chi'(H)\sim\chi'_f(H)
 \qquad\text{as }\chi'_f(H)\longrightarrow\infty.
\end{equation}

\begin{theorem}[Disproof of Kahn's Conjecture 1.2 for triples]\label{thm:main}
For every integer \(q\ge2\) there is a \(3\)-uniform multihypergraph
\(H\) with \(D=F=C_2=C_3=3q\) and
\[
 \chi'_\ell(H)\ge\chi'(H)\ge D+\frac{D}{3\,111\,903}.
\]
\end{theorem}

\begin{corollary}\label{cor:all}
For every fixed integer \(k\ge3\) and every integer \(q\ge2\) there
is a \(k\)-uniform multihypergraph \(H^{(k)}\) with
\(D=F=C_2=\cdots=C_k=3q\) and
\[
 \chi'_\ell(H^{(k)})\ge\chi'(H^{(k)})\ge D+\frac{D}{3\,111\,903}.
\]
\end{corollary}

\begin{proof}
Adjoin \(k-3\) new points to each triple support, private to that
support and shared by all its copies. Two jobs intersect precisely
when they did before, so the three indices are unchanged. Each new
point has degree at most \(D\). A support of multiplicity \(D\)
witnesses equality for every codegree up to \(k\).
\end{proof}
For \(k=2\), Kahn proved \eqref{eq:conj} for multigraphs, first
for the ordinary index~\cite{k96b} and then for lists~\cite{k00}.
For singletons all three indices equal \(D\) by greedy coloring.
Thus \(3\) is the least uniformity at which the conjecture fails.
In Corollary~\ref{cor:all} even a common list of
\(D+\lfloor D/4\,000\,000\rfloor\) colors fails. The comparison
between the two integral indices is a separate question.

\subsection{How large must the codegrees be?}

A support of multiplicity \(D\) meets no other support. It witnesses
the codegree equalities in Theorem~\ref{thm:main} but cannot account
for the gap. To separate the effect of the codegrees from the
presence of such a support, we prescribe both codegrees, even under
regularity and a partition into three vertex classes. We prove in
Theorem~\ref{thm:cap} that for all integers \(D\ge3\) and \(1\le u\le D\)
one can have
\[
 C_2=C_3=u,\qquad F=D,\qquad \chi'\ge D+u/400\,000\,000
\]
in a \(D\)-regular tripartite triple system. Distinct supports meet
in at most one point. Thus no \(o(u)\) bound on the excess can hold
uniformly in \(D\), even when \(u\to\infty\) and \(u=o(D)\).

Pippenger and Spencer~\cite{ps} proved \(\chi'=(1+o(1))D\) under
near-regularity, fixed uniformity and \(C_2=o(D)\).
Kahn~\cite{k96a} obtained the list upper bound without near-regularity.
See also~\cite{k96lp,mr} and~\cite[Theorems~2.3, 2.4 and 2.9,
Conjecture~2.5]{survey}. Thus in the regular tripartite class just
described, the worst excess over \(F\), for either integral index,
is \(o(D)\) exactly when \(u=o(D)\).

Related preprints of the authors address different restrictions.
Theorem~1 of~\cite{pw} gives two sufficient conditions for a power
saving above \(F\), recalled in Section~\ref{sec:split}.
For simple triples the error is \(O(D^{71/72})\)
by~\cite[Theorem~1]{dichotomy}. For simple quadruples the threshold
in terms of \(C_3\) is given in~\cite[Corollary~3]{phase}. These
settings are related since
adding one new point \emph{per job} to a repeated triple system
preserves conflicts and \(C_3\) while making the supports distinct.
The construction in~\cite[Sections~3--4]{dichotomy} also gives a
larger numerical gap, at least \(D/17\,943\) when \(3\mid D\), on
its repeated triple system before this extension. Here we prescribe
both codegrees in regular tripartite triples. The same system works
for every odd replication, whereas doubling gives exact equality.
Testing the digits of a coordinate separately also reduces the order
of the examples (Corollary~\ref{cor:size}).

\subsection{How the gap arises}

Give each \(i\in[q]=\{1,\ldots,q\}\) three units of fractional
weight. At a point indexed by \(C\subseteq[q]\), the repeated triples
will leave free exactly the units indexed by \(C\). If two such points
have sets meeting only in \(i\), a single triple through them can use
only the three units of \(i\). We arrange the single triples in copies
of the Petersen graph, with a private third point on each edge. Each
copy can use three units of fractional weight, but cannot use three
colors.

The difficulty is that an integral coloring may change all the sets
of free colors. We assign a cost to each such change. For one color,
regard the presence of the color on a support as a bit. At a point of
degree \(D\) these bits sum to one unless the color misses the point.
Sections~\ref{sec:ports} and~\ref{sec:tests} turn these equations into
a stability statement for maps on the subsets of \([q]\). The key
estimate in Section~\ref{sec:main} assigns an arbitrary matching to
one coordinate. If the matching misses \(h\) of certain specified
points, it uses at most \(410h\) Petersen edges from other coordinates.
In a coloring with \(D+t\) colors, each specified point contributes
exactly \(t\) misses. Counting over the Petersen copies then forces
\(t\) to grow linearly with \(q\).

Section~\ref{sec:split} separates the multiplicities into two ranges.
For large \(D\) the repeated triples admit a \(D\)-coloring and the
single triples admit list coloring from \(D+2\) colors. The gap arises when the two
colorings must agree on which colors are free. Section~\ref{sec:cap}
shows how to split a repeated triple without losing this constraint.

We also study what happens when every multiplicity is large.
Theorem~\ref{thm:pure} derives an ordinary coloring obstruction from
the integrality of the number of colors assigned to each coordinate.
Theorem~\ref{thm:cubic} gives a list obstruction even when the graph
of intersecting supports is cubic and bipartite. For the family
on \(O(b)\) support vertices, where \(b\) is the common multiplicity,
Sections~\ref{sec:cubic} and~\ref{sec:sampling} give matching bounds
up to a constant factor on the excess in both list models.

\section{Realizing repeated variables by triples}\label{sec:ports}

A variable \(z\) has a prescribed set \(S_z\subseteq[q]\). Its
intended value at \(i\) is \(\ind_{\{i\in S_z\}}\). A positive
literal reads that value and a negative literal reads its complement.
We want to impose equations requiring exactly one of several literals
to be true. A point shared by the corresponding triples expresses one
equation whenever the matching covers the point. To use the same
variable many times we need to copy its value while using only three
points per support.

\begin{lemma}\label{lem:escape}
For each \(n\ge1\) there are sixteen permutations
\(\pi_1,\ldots,\pi_{16}\) of \([n]\) such that for every
\(U\subseteq[n]\) of size \(1\le u\le n/2\), at least \(u\) arcs
\((j,\pi_s(j))\) leave \(U\), counted with multiplicity.
\end{lemma}

\begin{proof}
Choose the permutations independently and uniformly. Failure for a
given \(U\) requires at least \(15u\) of its \(16u\) images to lie in
\(U\). Within one permutation the probability that \(a\) specified
images lie in \(U\) is at most \((u/n)^a\), by sampling without
replacement. The probability of any failure at size \(u\) is at most
\[
 \binom nu\binom{16u}{u}(u/n)^{15u}
 \le \bigl[144(u/n)^{14}\bigr]^u.
\]
Here \(\binom mu(u/m)^u\le(1+u/m)^m\le e^u<3^u\).
The sum is less than one since \(144/2^{14}<1/2\).
For \(n=1\) the condition is vacuous.
\end{proof}

\subsection{The supports}

Give each occurrence of a literal its own \emph{port}, meaning a
vacant position in a triple. This includes repeated occurrences and
the ports used later at endpoints of graph edges. Omit variables with
no occurrences. For a variable with \(n\) ports take permutations as
in Lemma~\ref{lem:escape}, for instance the lexicographically first
such tuple. Loops and repeated arcs are allowed.

For each port \(j\) make a cycle of \(34\) nodes in the order
\[
 P_{j,0},N_{j,0},P_{j,1},N_{j,1},\ldots,P_{j,16},N_{j,16}.
\]
Each node represents a support. Each cycle edge gives a fresh point
shared by its two ends. For every \(j\) and \(1\le s\le16\) make a
further point shared by \(P_{j,s}\) and \(N_{\pi_s(j),s}\). Call
these two kinds of points \emph{links}. There are \(50n\) links.
Each node of nonzero second index now has three points, since
\(\pi_s\) is a permutation. Use the third position of \(P_{j,0}\)
for a positive occurrence and that of \(N_{j,0}\) for a negative
one. Give the unused position a private point. For each equation
put a single fresh point in all its ports. Every support has three
distinct points, and its pair of cycle points identifies it even
when two neighbors also share a permutation link.

In the first construction \(D=3q\). The multiplicities at the two
kinds of nodes are
\[
 m(P_{j,s})=3|S_z|,\qquad m(N_{j,s})=3(q-|S_z|).
\]
A node of multiplicity zero stays in the notation and contributes no
job. Every link has degree \(D\). The same holds at an equation point
whenever the sets of coordinates satisfying its literals partition
\([q]\). For a fixed \(i\), take all positive nodes of each variable
true at \(i\) and all negative nodes of each variable false at \(i\).
Choosing one job at each selected node covers every link and every
such equation point exactly once.

\subsection{Reading an arbitrary matching}

Designate all links and equation points, together with the endpoints
introduced in Section~\ref{sec:main} when those are present. Private
points are never designated. A \emph{hole} of a matching is a
designated point it misses. The bit at a node records whether the
matching uses one of its jobs. In particular a deleted node has bit
zero. At a link the two bits sum to at most one, with equality
precisely when the link is covered.

\begin{lemma}\label{lem:ports}
For any matching, let \(a\) count its missed cycle links. One can
assign bits to all variables so that at most \(9a\) ports in total disagree
with their literals. This holds for arbitrary multiplicities,
including zero.
\end{lemma}

\begin{proof}
Fix a variable and call a cycle defective if it has a missed cycle
link. A cycle with \(s\) selected nodes misses \(34-2s\) cycle links.
Thus each defective cycle costs at least two misses. Every other
cycle alternates and has a well-defined value on its positive nodes.

Let \(U\) consist of the sound cycles of value one, \(V\) of the
sound cycles of value zero, and let \(d\) count the defective cycles.
No arc can go from \(U\) to \(V\), since its two incident nodes
would both be selected. The number of arcs leaving \(U\) equals the
number entering it, as each permutation is bijective. Apply
Lemma~\ref{lem:escape} to the smaller of \(U\) and its complement
(the empty case is immediate). At least \(\min\{|U|,|V|\}\) arcs
leave \(U\), all ending at defective cycles. Hence
\(\min\{|U|,|V|\}\le16d\). Taking the majority on sound cycles,
arbitrarily in a tie, gives at most \(17d\) errors. Sum over variables
and use \(17/2\le9\).
\end{proof}

\section{Linearity and intersection}\label{sec:tests}

Let \(M=4^q\). For every \(A\subseteq[q]\) take a variable \(X_A\)
with prescribed set \(A\). Encode an ordered pair \((A,B)\) as a
word \(w\) of length \(q\) over \(00,01,10,11\), the two bits at each
position recording membership in \(A\) and \(B\). Write \(C_{ab}(w)\)
for the positions with symbol \(ab\), and put \(C(w)=C_{11}(w)=A\cap B\).
For each word introduce four new variables \(Y_{w,ab}\) with
prescribed sets \(C_{ab}(w)\). Suppressing \(w\) on the \(Y\)'s,
require exactly one true literal in each row of
\begin{equation}\label{eq:rows}
 \begin{array}{llll}
 Y_{00}&Y_{01}&Y_{10}&Y_{11}\\
 Y_{10}&Y_{11}&\neg X_A\\
 Y_{01}&Y_{11}&\neg X_B\\
 Y_{01}&Y_{10}&\neg X_{A\triangle B}\\
 Y_{11}&\neg X_{A\cap B}.
 \end{array}
\end{equation}
Each row partitions the coordinates by its literal sets. There are
\(4+3+3+3+2=15\) ports per word. Variables with different names
remain distinct even if their prescribed sets agree.

Fix a matching. Decode all variables by Lemma~\ref{lem:ports}, and
write \(f(A)\) for the value of \(X_A\). A word passes if the decoded
values satisfy all five rows. At a covered equation point exactly one
of its actual port bits is one. Hence a failed word has an equation
hole or an incorrect port. Different words have disjoint sets of
equation points and occurrences. If \(a\) counts missed cycle links
and \(e\) missed equation points, the fraction \(\delta\) of failed
words therefore satisfies
\begin{equation}\label{eq:failed}
 \delta M\le e+9a\le9h.
\end{equation}
For a passing word the first three rows select precisely the cell
\((f(A),f(B))\). The last two give
\begin{equation}\label{eq:identities}
 f(A\triangle B)=f(A)\oplus f(B),\qquad
 f(A\cap B)=f(A)f(B),
\end{equation}
where \(\oplus\) is addition modulo two.

The first identity alone permits every parity. We need a single
coordinate, and we will read the decoded function at intersections.
For uniform independent \(A,B\), a given coordinate belongs to
\(A\cap B\) with probability \(1/4\). A small error on uniform
subsets need not stay small under this change of measure.

\begin{lemma}\label{lem:test}
Suppose the identities in~\eqref{eq:identities} hold outside a
fraction at most \(\delta\) of the ordered pairs. There is a parity
\(g(A)=|A\cap S|\bmod 2\) such that, for independent uniform \(A,B\),
\begin{equation}\label{eq:stable}
 \Pr[f(A)\ne g(A)]\le\delta,\qquad
 \Pr[f(A\cap B)\ne g(A)g(B)]\le3\delta.
\end{equation}
If \(|S|\ge2\) then \(\delta\ge1/24\).
\end{lemma}

\begin{proof}
We use the Fourier analysis of the Blum--Luby--Rubinfeld
test~\cite{blr,bchks}. Put \(u(A)=(-1)^{f(A)}\),
\(\psi_S(A)=(-1)^{|S\cap A|}\) and
\(\widehat u(S)=\E_A u(A)\psi_S(A)\). For distinct \(S,T\), toggling
a coordinate of \(S\triangle T\) reverses the sign of
\(\psi_S\psi_T\). Thus the \(2^q\) characters form an orthonormal
basis. Expanding the three factors below and using
\(\psi_S(A\triangle B)=\psi_S(A)\psi_S(B)\) leaves only terms with
three equal indices. We obtain
\[
 1-2\delta
 \le \E_{A,B}u(A)u(B)u(A\triangle B)
 =\sum_S\widehat u(S)^3
 \le\max_S\widehat u(S),
\]
since \(\sum_S\widehat u(S)^2=\E u^2=1\).
For a maximizing \(S\) the parity \(g(A)=|A\cap S|\bmod 2\)
therefore differs from \(f\) with probability at most \(\delta\).
Using the intersection identity and allowing errors at \(A\) and
at \(B\) gives the second bound in~\eqref{eq:stable}. This step
requires no estimate for the error of the parity on a biased input.

Suppose that \(S\) contains two distinct positions. Expose all other
symbols of \(w\) and condition on neither chosen position lying in
\(A\cap B\), an event of probability \(9/16\). Now \(A\cap B\) is
fixed. The two remaining symbols are independent and uniform on
\(\{00,01,10\}\). Their bitwise sum modulo two takes the values
\(00,01,10,11\) with respective counts \(3,2,2,2\) among the nine
possibilities. The exposed symbols merely translate this distribution
for \((g(A),g(B))\). Its product bit is one exactly at \(11\), so it
differs from either prescribed bit with probability at least \(2/9\).
The second probability in~\eqref{eq:stable} is therefore at least
\((9/16)(2/9)=1/8\), giving \(\delta\ge1/24\).
\end{proof}

\section{The Petersen copies and the linear gap}\label{sec:main}

We now specify the single triples, called \emph{light jobs}, and the
additional ports through which they meet the variable supports.
Throughout this section \(q\ge2\) and \(D=3q\).

\subsection{A fractional coloring of weight three}

Let \(P\) be the Petersen graph with vertices \(u_j,v_j\) for
\(j\in\mathbb Z/5\mathbb Z\), outer edges \(u_ju_{j+1}\), inner
edges \(v_jv_{j+2}\), and spokes \(u_jv_j\). Each perfect matching
uses an odd number of spokes, by counting the outer vertices left
over. Three spokes would leave two indices adjacent on both cycles,
which is impossible. All five spokes give one matching. With just
spoke \(j\), each remaining path on four vertices has a unique
perfect matching. This gives five more matchings. Every spoke occurs
twice. By rotation the ten outer occurrences and the ten inner
occurrences are also distributed twice to each edge of their kind.
Thus a uniform perfect matching contains each edge with probability
\(1/3\).

The complement of the five spokes consists of two \(5\)-cycles.
For the matching with just spoke \(0\) the complementary cycles are
\[
 (u_0,u_1,v_1,v_4,u_4),\qquad (v_0,v_2,u_2,u_3,v_3).
\]
Rotation gives the other four cases. A proper \(3\)-edge-coloring
of a cubic graph would make each color a perfect matching and the
two other colors alternate on its complement. These odd cycles
preclude such a coloring.

\subsection{Placing the copies}
Identify \(11,00,01,10\), in that order, with \(0,1,2,3\) modulo
four. Thus \(C(w)\) is the set of zero positions. Fix the following
proper vertex coloring of \(P\), also used for the tripartition later.
\[
 (\lambda(u_0),\ldots,\lambda(u_4))=(0,1,0,1,2),\qquad
 (\lambda(v_0),\ldots,\lambda(v_4))=(1,0,2,2,1).
\]
Create \(10M\) distinct points \((r,w)\), one for each vertex \(r\)
of \(P\) and word \(w\). At each such \emph{endpoint} put a negative
port of \(X_{C(w)}\). These ten further occurrences per word are
included when forming the cycles in Section~\ref{sec:ports}.
For every \(i\in[q]\) and word \(z\) on the other \(q-1\) positions,
place a copy of \(P\) on the points \((r,w_r)\), where
\begin{equation}\label{eq:shifts}
 w_r(i)=0,\qquad
 w_r(j)=z(j)+\lambda(r)\pmod 4\quad(j\ne i).
\end{equation}
Make each edge into a single triple by adjoining its own new private
point. Call \(i\) the \emph{mode} of this copy and of its jobs.

For fixed \(i\) the \(M/4\) copies are vertex-disjoint. Indeed,
\((r,w)\) occurs precisely when \(i\in C(w)\), and subtracting
\(\lambda(r)\) at every other position recovers \(z\) uniquely. If \(rs\) is an
edge, the two shifts differ, so the words cannot both vanish at any
other position. Hence
\begin{equation}\label{eq:unique}
 C(w_r)\cap C(w_s)=\{i\}.
\end{equation}
In particular a pair of endpoints determines the mode of any edge
between them. Within that mode the copies are disjoint and simple,
so the light triples form a linear hypergraph.

The light degree of \((r,w)\) is \(3|C(w)|\). Its negative port has
multiplicity \(3(q-|C(w)|)\), bringing the degree to \(D\).
With \(25M\) ports the total number of designated points is
\begin{equation}\label{eq:sites}
 (50\cdot25+5+10)M=1265M.
\end{equation}
Every one has degree \(D\), and each private point has degree at
most \(D\). A negative node of \(X_\varnothing\) has multiplicity
\(D\), so \(C_2=C_3=D\).

\subsection{An exact fractional optimum}
For each coordinate \(i\), form six matchings. In all copies of
mode \(i\) use the six perfect matchings in a common order, and take
no light jobs of other modes. Select the variable nodes prescribed
at \(i\). Their negative ports occupy exactly the endpoints outside
the mode-\(i\) copies, and they cover all links and equations once.
At each node partition the labels into groups of three indexed by
the coordinates selecting it. Use the three labels of group \(i\)
twice each in the six matchings.

Each job occurs exactly twice, so weighting the \(6q\) matchings
by \(1/2\) gives \(F=D\). On the variable supports alone we obtain
an ordinary \(D\)-coloring by using each coordinate three times,
once for each label in its group. By~\eqref{eq:unique}, a light
edge has exactly its three mode colors free at both endpoints.

\paragraph{What equality forces.}
Every optimal fractional coloring has the same distribution on
each Petersen copy. Normalize
its weights by \(D\). Each designated point is covered almost surely,
so all are covered simultaneously. With \(h=0\) the cycles alternate
and all rows pass. By Lemma~\ref{lem:test} the decoded map is zero or
a coordinate. It takes value one at \([q]\), since the negative nodes
there have multiplicity zero. The rows now fix all the cell variables.
By~\eqref{eq:unique}, only light jobs of that coordinate can occur,
and they must cover every free endpoint. Thus we get a perfect
matching in each of its copies.

A positive node of \(X_{\{i\}}\) is selected precisely in mode \(i\)
and has three labels. Hence the mode is uniform. For a fixed copy, each edge
has conditional probability \((1/D)/(1/q)=1/3\) given its mode. If \(p\) is the
probability of taking all spokes, each of the five one-spoke matchings
has probability \(1/3-p\). Since \(p+5(1/3-p)=1\), all six probabilities
are \(1/6\). No independence between copies is asserted.

\subsection{The cost of changing the available colors}

\begin{lemma}\label{lem:mode}
Every matching with \(h\) holes can be assigned a mode so that at
most \(410h\) light jobs have a different mode. This remains true
after deleting any variable supports, with the same designated points.
\end{lemma}

\begin{proof}
Use the parity in Lemma~\ref{lem:test}. Mark all ten endpoints of
each word for which \(f(C(w))\ne g(A)g(B)\), and any endpoint whose
negative port is incorrect. By~\eqref{eq:failed} the number marked is
at most \(30\delta M+9h\le279h\). If a light job uses an unmarked
endpoint then \(g(A)g(B)=1\), since its negative port is unoccupied.

If \(S=\{i\}\), a light job with two unmarked ends has mode \(i\)
by~\eqref{eq:unique}. If \(S=\varnothing\), every light job meets
a mark and we assign any mode. In both cases a marked point pays
for at most one job.

Suppose \(|S|\ge2\). We use the endpoint count
of~\cite[Section~4]{dichotomy}. As \(A,B\) range over all pairs
the parity bits are independent and fair,
so the product is one on exactly \(M/4\) words. Counting both ends
of each light job, their total number is at most
\[
 \tfrac12(10M/4+30\delta M+9h)
 \le45\delta M+9h/2\le410h,
\]
where \(M\le24\delta M\) by Lemma~\ref{lem:test}.
Again assign any mode. Deleted nodes simply have bit zero.
\end{proof}

\paragraph{The defect of an odd multiple.}
For odd \(b\ge1\), in any edge coloring of \(bP\), at least
\begin{equation}\label{eq:defect}
 2(3b+1-\ell)
\end{equation}
edges have colors outside any prescribed set of \(\ell\) colors.
The obstruction to a \(3b\)-coloring is a special case of a result
of Gr\"unewald and Steffen (see~\cite[Lemma~3.1]{mmsw}), since
\((b-1)P\) is a sum of perfect matchings. We give the short argument
to show how the same marginals arise again.

In a \(3b\)-coloring every color class projects to a perfect matching
of \(P\). A uniform class contains each edge of \(P\) with probability
\(1/3\). By the spoke calculation above, each of the six matchings
would have to occur \(b/2\) times. Nor can just one edge have a color
outside the prescribed \(3b\). On removing it, its ends each miss
one prescribed color and every other vertex sees all \(3b\). Each
color misses an even number of vertices, so the two missing colors
coincide and we could put the edge back in that color. For
\(\ell<3b\) use \(5(3b-\ell)\ge2(3b+1-\ell)\), since a matching has at
most five edges. For \(\ell>3b\) the bound is automatic. This
two-edge count is used for a different family of Petersen
multigraphs in~\cite[Sections~2 and~4]{dichotomy}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We prove the same additive bound for every odd \(b\), taking
\(b=1\) for the theorem. Fix a coloring of \(bH\) with \(bD+t\)
colors, allowing empty classes. Each class projects to a matching
of \(H\), with the same holes. Assign each class a mode by
Lemma~\ref{lem:mode}. Let \(\ell_i\) count the colors assigned to
\(i\), so \(\sum_i\ell_i=bD+t\). In each copy of mode \(i\),
\eqref{eq:defect} counts jobs using colors assigned elsewhere.

Each designated point misses exactly \(t\) colors. Writing \(h_c\)
for the holes of color \(c\), we obtain
\begin{equation}\label{eq:count}
 \frac M2(q-t)=\frac M4\sum_{i=1}^q2(3b+1-\ell_i)
 \le410\sum_c h_c=410\cdot1265Mt .
\end{equation}
Thus \(q\le(1+820\cdot1265)t=1\,037\,301t\). Recall that \(D=3q\).
\end{proof}
For even \(b\) the double cover gives a \(bD\)-coloring of \(bH\)
by using each matching \(b/2\) times and assigning the \(b\)
occurrences of each job to its distinct copies.

\section{Separating the multiplicities}\label{sec:split}

For comparison, fix \(0<\gamma\le1\) and put
\(\tau=D^{1-\gamma}\) and \(s=D^{\gamma/511}\). Let \(G_\tau\)
be the graph on the ground points in which \(x,y\) are adjacent
when \(d_H(\{x,y\})>\tau\). Denote its closed balls by \(B(x,r)\).
For triples the two alternative hypotheses of
Peng and Wu~\cite[Theorem~1]{pw} are
\[
 \begin{array}{ll}
 \mathrm{(H1)} & C_3\le D^{1-\gamma},\\[2pt]
 \mathrm{(H2)} & |B(x,2\lceil s^2\rceil+6)|\le s^{12}
                   \quad\text{for every }x.
 \end{array}
\]
Either suffices for \(\chi'_\ell\le F+O_\gamma(D^{1-\gamma/511})\),
uniformly in the order. The exponent denominator in rank three is
\((\lfloor3/2\rfloor+6)(3^2+6\cdot3+46)=511\).

\begin{theorem}[Coupling heavy and light triples]\label{thm:split}
For every integer \(q\ge2\) there is a \(3\)-uniform multihypergraph
\(H\) with \(D=F=C_2=C_3=3q\), all nonzero multiplicities in
\(\{1\}\cup[D/8,D]\), and
\[
 \chi'_\ell(H)\ge\chi'(H)\ge D+\frac{D}{3\,111\,903}-13.
\]
For \(D>8\) let \(\HH\) consist of the supports of multiplicity at
least \(D/8\) with all their copies, and \(\HL\) of those of
multiplicity one.
\begin{enumerate}
\item[\textup{(i)}] \(F(\HH)=\chi'(\HH)=D\), and at most four
heavy supports contain any point.
\item[\textup{(ii)}] \(\HL\) is simple and linear, \(F(\HL)=D\),
and \(\chi'_\ell(\HL)\le D+2\).
\item[\textup{(iii)}] For every fixed \(0<\gamma\le1\), the full
system fails both \textup{(H1)} and \textup{(H2)} for all sufficiently
large \(D\).
\end{enumerate}
\end{theorem}

\begin{proof}
Delete every variable support of multiplicity less than \(D/8\),
leaving all light jobs in place. To bound the cost, fix one of the
\(25\) occurrence positions in a word and one of the \(34\) nodes
in its cycle. Let \(p\) be the fraction of coordinates selecting
this node. For a uniform word the size of the underlying variable's
set is binomial with \(q\) trials and parameter \(1/2\) or \(1/4\).
Indeed \(A,B,A\triangle B\) have fair membership bits, and each
cell, including the intersection used at the endpoints, has probability
\(1/4\) independently at each position. A negative node takes the
complement. Thus for either polarity
\begin{equation}\label{eq:variance}
 \E p\ge1/4,\qquad \Var(p)\le1/(4q),\qquad
 \Pr[p<1/8]\le16/q,
\end{equation}
the last bound following by taking the second moment about the mean.
This calculation counts occurrences even when some variables coincide.

A deleted node costs less than \(D/8\), so the expected loss at a
fixed position is at most \((D/8)(16/q)=6\). Each deleted job
accounts for at most three designated incidences. Consequently
\[
 \sum_{x\in\mathcal D}(D-d_H(x))
 \le3\cdot34\cdot25\cdot6M=15\,300M
\]
on the original designated set \(\mathcal D\).
In any coloring with \(D+t\) colors, the hole count used
in~\eqref{eq:count} becomes
\(\sum_c h_c\le(1265t+15\,300)M\), with the same lower count.
Hence \(q\le1\,037\,301t+820\cdot15\,300\). The resulting loss in
the bound on \(t\) is less than \(15\,300/1265<13\).

Restricting the fractional coloring to the remaining jobs gives
\(F\le D\), and a negative node of \(X_\varnothing\) still has
multiplicity \(D\). This proves all the parameter equalities.
For \(D>8\) the remaining variable supports form exactly \(\HH\).
They inherit the ordinary \(D\)-coloring. There are at most four
at an equation point by \eqref{eq:rows}, at most two at a link and
at most one elsewhere. The light triples are linear by
\eqref{eq:unique}. An endpoint with \(C(w)=[q]\) has light degree
\(D\), so restricting the fractional coloring gives \(F(\HL)=D\).
For every light job the coordinate sets of its endpoints have
total size at most \(q+1\) by~\eqref{eq:unique}. Its third point is
private, so it meets at most \(3(q+1)-2=D+1\) other light jobs.
Greedy list coloring proves \textup{(ii)}.
For each fixed \(0<\gamma<1\) the cutoff \(m\ge D^{1-\gamma}\)
selects exactly \(\HH\) once \(D^\gamma\ge8\) and \(D>1\).

It remains to check the full system. Since \(C_3=D\), \textup{(H1)}
fails. Choose \(|A|=\lfloor q/2\rfloor\). The variable \(X_A\)
has at least \(2^q\) ports from the second row of \eqref{eq:rows}
alone, one for each \(B\). Both polarities have multiplicity at
least \(D/3\), so every node of every cycle of this variable survives.
If \(D^\gamma>3\), its three points span a triangle of \(G_\tau\).

On the set of cycles of this variable, ignore the directions of the
permutation arcs. A set of \(u\) cycles, at most half the total, has
at least \(u/16\) outside neighbors since at most sixteen outgoing
arcs can arrive at any one outside cycle. Choose one cycle link as a
representative on each cycle. Consecutive cycle links are adjacent
in \(G_\tau\), so within a cycle any two are at distance at most
\(17\). Crossing a permutation link takes two more steps between
suitable cycle links. Representatives of adjacent cycles are thus
at distance at most \(17+2+17=36\).

With \(j=\lfloor s^2/36\rfloor\), iteration from any representative
\(x\) up to the first time half the cycles have been reached gives
\[
 |B(x,36j)|\ge\min\{2^{q-1},(17/16)^j\}>s^{12}
\]
for all sufficiently large \(D\). Indeed \(q=D/3\) and
\(s^2/\log s\to\infty\) for each fixed \(\gamma>0\).
As \(36j\le2\lceil s^2\rceil+6\), this proves \textup{(iii)}.
\end{proof}

Thus in either sufficient condition the restriction cannot simply
be dropped without replacement, even for ordinary edge coloring.
In particular, controlling the two parts separately at their own
maximum degrees gives no uniform \(F+o(D)\) bound for their union.

\section{Prescribing both codegrees}\label{sec:cap}

A triple system is \emph{tripartite} if its points have three parts
and each triple meets each part once. In a double cover by matchings every labeled job occurs exactly
twice. Matchings in the cover may repeat.

\begin{theorem}\label{thm:cap}
For integers \(D\ge3\) and \(1\le u\le D\) there is a \(D\)-regular
tripartite triple system \(R\) with \(C_2=C_3=u\) in which distinct
supports meet in at most one point. It admits a double cover by
\(2D\) perfect matchings. For every positive integer \(b\) we have
\(\chi'_f(bR)=bD\) and
\begin{equation}\label{eq:odd}
 \begin{aligned}
  \chi'(bR)-bD&=0 &&\text{if \(b\) is even},\\
  \frac{u}{400\,000\,000}\le\chi'(bR)-bD&\le\lfloor D/3\rfloor
       &&\text{if \(b\) is odd}.
 \end{aligned}
\end{equation}
\end{theorem}

Simply splitting a repeated triple into smaller groups leaves all
copies on the same three points. Giving each group fresh points,
on the other hand, may destroy the agreement of the color sets at
the original points. We use a bipartite graph to compare the
\emph{whole} set at each point with one common multiset of colors.
The number of vertices on one side controls the loss.

\subsection{Replacing a family of supports}

\begin{lemma}\label{lem:transfer}
Let \(H\) be a triple system of maximum degree \(D\ge1\) with a double
cover by \(2D\) matchings. Mark a family of supports, at most \(s\)
through each point. Suppose the unmarked jobs are tripartite
and any two distinct unmarked jobs meet in at most one point.
For an integer \(1\le u\le D\) put \(r=\lceil D/u\rceil\).
There is a tripartite triple system \(J\) of the same maximum degree
with a double cover by \(2D\) matchings, distinct supports meeting
in at most one point, and maximum multiplicity at most \(u\).
For every integer \(b\ge1\),
\begin{equation}\label{eq:transfer}
 \chi'(bJ)\le\chi'(bH),\qquad
 \chi'(bH)-bD\le(1+9sr)(\chi'(bJ)-bD).
\end{equation}
If a marked support has multiplicity \(D\), we can have \(C_2(J)=C_3(J)=u\).
\end{lemma}

\begin{proof}
Keep the unmarked jobs and fix their tripartition, assigning unused
old points to arbitrary parts. Work separately on each marked
support \(E=\{x_1,x_2,x_3\}\) of multiplicity \(m\).
Write \(m=m_1+\cdots+m_r\), filling the groups in order up to \(u\)
and allowing zeros. For each \(i\in[r]\) replace group \(i\) by
\(m_i\) copies of the central triple
\(\{p_{1i},p_{2i},p_{3i}\}\), with \(p_{ji}\) a fresh point in
part \(j\).

For each \(j\in\{1,2,3\}\) construct a separate array with rows
\(p_{j1},\ldots,p_{jr},x_j\) and \(r\) fresh columns. Start on the first \(r\) rows with a
circulant matrix of nonnegative integers at most \(u\), with every
row and column sum \(D\) and diagonal entries \(u\). For instance,
cyclically shift the row consisting of \(r-1\) entries \(u\) and
one entry \(D-(r-1)u\), starting with \(u\) on the diagonal
(when \(r=1\), \(D=u\)). In column \(i\) move \(m_i\) units from
the diagonal to row \(x_j\). Thus
\[
 \begin{array}{c|ccc}
 &\text{row }p_{ji}&\text{row }x_j&\text{each column}\\ \hline
 \text{sum}& D-m_i &m&D
 \end{array}.
\]
Each column point lies in a part different from both \(j\) and
the part of \(x_j\). Turn every positive entry into that many copies
of the triple consisting of its row, its column and a fresh point
in the remaining part, private to the entry.

The arrays use disjoint sets of fresh column and private points.
The old degrees are unchanged and the central and column points
have degree \(D\). Two different entries share at most a row or a
column. A central triple meets an entry only at a row point, and
the only old point in an array is \(x_j\). This proves the incidence
claims. When \(m=D\), the first central triple has multiplicity \(u\).

\emph{Lifting a coloring or a double cover.}
Temporarily complete each array by a last column having entries
\(m_i\) at \(p_{ji}\) and \(D-m\) at \(x_j\). Regard it as a
\(D\)-regular bipartite multigraph. Factor it into \(D\) perfect
matchings by repeated use of Hall's theorem (the \(D\) edges per
row give Hall's inequality by counting, and regularity persists).
Index the last-column edges at \(p_{ji}\) by the old labels in group
\(i\), in the same way for the three arrays.

In a round using an old label, take its central job. In each array
use the factor containing the edge of that label, omitting the last
column. This leaves the corresponding central row free and uses
\(x_j\). In a round missing \(E\), a factor ending at \(x_j\) leaves
\(x_j\) free. For the double cover there are \(2(D-m)\) such rounds,
so use each of these \(D-m\) factors twice. Every entry job now
occurs twice. For an ordinary coloring use each of the \(D-m\)
factors once in distinct colors missing \(E\), leaving this array
empty in any remaining colors. These choices are compatible across
supports because the use of old points only reproduces old incidences.

\emph{Projecting a coloring.}
In a coloring of \(J\) with \(D+t\) colors let \(k_c\) count central
jobs of color \(c\) for \(E\), possibly more than one. Let \(A_j\)
be the set of colors at \(x_j\) in its array, so \(|A_j|=m\). Color \(c\) can use at
most \(r-k_c+\ind_{\{c\in A_j\}}\) entries there, by counting rows.
Thus \(c\) misses at least \((k_c-\ind_{\{c\in A_j\}})_+\)
columns, where \(z_+=\max\{z,0\}\). Each column misses \(t\) colors, so
\[
 \sum_c(k_c-\ind_{\{c\in A_j\}})_+\le rt,\qquad
 m-|A_1\cap A_2\cap A_3|\le3rt .
\]
Indeed \(\sum_c k_c=m\), and each positive difference from the
minimum of the three indicators is bounded by the sum of the three
positive differences. Using the multiset here accounts for repeated
central colors even if all three arrays use that color.

Assign the common colors to distinct old labels of \(E\). These
partial colorings are proper together with all unmarked jobs, by
the incidences at the old points. The remaining jobs have maximum
degree at most \(3srt\). Greedy coloring needs at most \(9srt\)
fresh colors, proving~\eqref{eq:transfer} for \(b=1\).

For general \(b\), multiply all entries, group sizes and degrees
by \(b\), keeping the same arrays and the same marked supports.
The factorization and projection arguments apply with \(bD\) in
place of \(D\). The unmarked jobs are copied unchanged in both
directions. Their linearity was needed only for the incidence
claim about \(J\).
\end{proof}

\subsection{All degrees and regularity}

\begin{proof}[Proof of Theorem~\ref{thm:cap}]
Write \(D=3p+z\), \(0\le z\le2\). Use \(q=p+z\) coordinates,
the first \(p\) of weight three and the others of weight one.
At each variable node take the sum of the weights selecting it as
its multiplicity. In a weight-one mode keep only the five spokes of
each Petersen copy. Every designated point still has degree \(D\).
At \((r,w)\) the light degree is the total weight of \(C(w)\),
with the complementary weight on its negative port. At links and
equations the incident coordinate sets partition \([q]\). This works also at
\(q=1\), where the shifts on the empty set are unique.

Use six rounds for each weight-three mode as before and two identical
rounds with all spokes for each weight-one mode. The selecting
coordinate now contributes as many labels to a variable node as its
weight, each used twice. This gives the required double cover.
For an ordinary coloring use disjoint palettes of four colors for
each weight-three mode and one for each weight-one mode. A Petersen
graph uses four by giving the spokes one color and the two cycles
the other three. Use three of the four colors on the corresponding
variable labels, and the sole color for a weight-one label.
This costs \(D+p\).

Denote this weighted construction by \(H\).
For odd \(b\), color \(bH\) with \(bD+t\) colors. Project each class
to \(H\). Lemma~\ref{lem:mode} uses only the port bits, the endpoint
count and~\eqref{eq:unique}, all unchanged. A weight-three copy
contributes at least \(2(3b+1-\ell_i)\) exceptions by~\eqref{eq:defect}.
In a weight-one copy each bundle of \(b\) parallel spokes needs \(b\)
colors, giving at least \(5(b-\ell_i)_+\ge2(b-\ell_i)\) exceptions.
Thus the left side of~\eqref{eq:count} becomes
\((M/2)((3b+1)p+bz-bD-t)=(M/2)(p-t)\), giving
\(\chi'(bH)-bD\ge p/1\,037\,301\).

Mark the variable supports. At most four meet a point, and the
light jobs are linear and tripartite by the three values of
\(\lambda\), giving each private point the remaining part.
A negative node of \(X_\varnothing\) has multiplicity \(D\).
Apply Lemma~\ref{lem:transfer} with \(s=4\).
Since \(p\ge D/5\) and \(1+36\lceil D/u\rceil\le73D/u\),
\[
 \chi'(bJ)-bD\ge\frac{p}{1\,037\,301(1+36\lceil D/u\rceil)}
 \ge\frac{u}{400\,000\,000}.
\]

To obtain \(R\), adapt the transversal construction of
\cite[Section~5]{dichotomy}. Take copies of \(J\) indexed by \((a,y)\in\mathbb Z_3\times\mathbb Z_N\)
for odd \(N>D\), rotating the parts by \(a\). For each point \(x\)
of \(J\), each \(0\le h<D-d_J(x)\) and each \(y\in\mathbb Z_N\),
add the triple
\[
 \{(x,0,y),(x,1,y+h),(x,2,y+2h)\}.
\]
Each slope \(h\) covers every copy of \(x\) once. Two common points
determine the slope and intercept since \(2\) is invertible modulo
\(N\). A new triple meets each layer in at most one point, so the
maximum codegrees and the intersection property persist.

Repeat each round of the double cover simultaneously in all layers.
At \(x\) there are \(2(D-d_J(x))\) vacant rounds. Assign two to
each slope and insert all its triples in those rounds. This yields
\(2D\) perfect matchings covering every job twice, whence \(F=D\).
Taking \(b\) copies of the fractional coloring and using regularity
gives \(\chi'_f(bR)=bD\). The double cover gives equality in the
ordinary bound for even \(b\). We can color \(R\) with \(D+p\)
colors by lifting the coloring of \(H\) to \(J\) and assigning one
vacant color per slope at each \(x\). For odd \(b\), use this once
and the double cover for the remaining \(b-1\) copies. Restricting
to a layer \(bJ\) gives the lower bound. We need no common mode
across layers.
\end{proof}

\subsection{Shorter addresses for the modes}\label{sec:digits}

The number of words in Section~\ref{sec:main} is exponential in the
number of modes. We can trade a constant in the gap for a reduction
in the order. For instance, a pair of digits from \([m]\) addresses
\(m^2\) modes with only \(4^{2m}\) words. To recognize a mode at an
endpoint we need both digits to pass their tests.

\begin{corollary}\label{cor:size}
For any integer \(d\ge1\), Theorem~\ref{thm:cap} holds with lower
bound \(u/(400\,000\,000\,d\,4^{d-1})\) in~\eqref{eq:odd} and with
at most
\[
 O\bigl(dD^3\,4^{d\lceil D^{1/d}\rceil}\bigr)
\]
points, with an absolute implied constant. In particular, for
\(u=D\) and each fixed \(\varepsilon>0\), an excess of
\(\Omega_\varepsilon(D)\) is possible on
\(\exp(O_\varepsilon(D^\varepsilon))\) points, and an excess of
\(\Omega_\varepsilon(D^{1-\varepsilon})\) on \(D^{O_\varepsilon(1)}\)
points.
\end{corollary}

\begin{proof}
Use \(p,z,q\) and the weights from the proof of Theorem~\ref{thm:cap}.
Give the \(q\) modes distinct addresses in \([m]^d\), where
\(m=\lceil q^{1/d}\rceil\). Let \(W=(w_1,\ldots,w_d)\) range over
the \(L=4^{dm}\) tuples of words of length \(m\).
For digit \(j\) use one family \(X^j_A\), \(A\subseteq[m]\), shared
by \emph{all} tuples. Its prescribed set consists of the modes with
\(j\)-th digit in \(A\). For every \(W\) impose \eqref{eq:rows} on
each \(w_j\), using fresh cell variables for each \((W,j)\).

As in the weighted construction, a node receives one label per
unit of weight of the modes selecting it. A mode is free at a
Petersen endpoint \((r,W)\) if its address belongs to
\(\prod_j C(w_j)\). To implement this rule, form the conjunction
of the \(d\) variables \(X^j_{C(w_j)}\) by \(d-1\) successive binary
conjunctions for this tuple. For inputs \(U,V\), use the first
three rows of~\eqref{eq:rows} with \(U,V\) in place of \(X_A,X_B\)
and four new variables for the four joint values of the inputs.
Their prescribed sets are the corresponding classes of modes.
The \(11\) variable is the output. At each of the ten endpoints
use a negative port of the final result (the input itself for \(d=1\)).
This costs \(15d+10(d-1)+10=25d\) ports per tuple and at most
\(1265dL\) designated points in all, since there are
\(5d+3(d-1)\) equation points per tuple.

For a mode with address \((i_1,\ldots,i_d)\) apply
\eqref{eq:shifts} in each word at position \(i_j\), using the
same vertex \(r\) and independently ranging over the remaining
symbols in all words. This gives \(L/4^d\) disjoint copies for the
mode, using exactly its free endpoints. On an edge the two products
of sets intersect in just this address, by~\eqref{eq:unique} in
each digit. As before keep only the spokes in weight-one modes.
The degrees, double cover and ordinary upper bound follow as before
since every row partitions the modes and the free endpoints for
each mode are covered once in each of its rounds.

We check the error bound, since decoding separately for each tuple
would not give a common mode. For a matching with \(h\) holes,
decode all variables once by Lemma~\ref{lem:ports}. Let \(\delta_j\)
be the fraction of tuples failing the five rows for digit \(j\),
and let \(E\) count tuples with a failed conjunction row. These
tests have disjoint occurrences and equation points, so
\[
 L\sum_j\delta_j+E\le9h .
\]
For each \(j\) apply Lemma~\ref{lem:test} to the map read from
\(X^j\), obtaining a parity \(g_j\). Indeed the marginal word \(w_j\) is uniform and any failure
of~\eqref{eq:identities} forces failure of its rows irrespective of
the other words. Outside at most \(3L\sum_j\delta_j+E\) tuples
the decoded final bit is the product of the \(d\) predicted bits
\(g_j(A_j)g_j(B_j)\), where \(w_j\) represents \((A_j,B_j)\).
Mark the ten endpoints of each exceptional tuple, and all incorrect
endpoint ports. There are at most \(279h\) marks.

If every parity is a coordinate, an edge with two unmarked ends
must use the address they specify. If the address is unused or a
parity is zero, no such edge exists. Finally, if a parity has at
least two terms, then \(L\le24\delta_jL\le216h\), and its product
bit is one on only \(L/4\) tuples. Counting ends gives at most
\((10L/4+279h)/2\le410h\) light jobs. Thus the same \(410h\)
bound holds in every case, choosing any mode when necessary.

For odd \(b\) the count before replacement now gives
\[
 \frac{2L}{4^d}(p-t)\le410\cdot1265dLt,\qquad
 p\le 1\,037\,301\,d\,4^{d-1}t .
\]
The negative nodes for the empty set still attain \(D\), and the
number of variable supports at a point is still at most four.
Apply~\eqref{eq:transfer} and regularize as before. There are
\(O(dL)\) variable nodes and \(O(DL)\) light jobs. Each replacement
adds \(O(D^2)\) points, and we can take \(N\le D+2\) in the
regularization. This proves the order bound.

For the first consequence take a fixed \(d\ge1/\varepsilon\).
For the second take \(d=\lceil\log_a D\rceil\) with a fixed integer
\(a>4^{1/\varepsilon}\). Then \(m\le a\) and
\(d4^{d-1}=O_\varepsilon(D^\varepsilon)\).
\end{proof}

\section{An ordinary gap with only large multiplicities}\label{sec:pure}

The \emph{support conflict graph} \(G_0\) has the supports as
vertices, adjacent when they intersect. Write \(\Delta_0=\Delta(G_0)\).
The conflict graph of the jobs is obtained by replacing each vertex \(v\) by
a clique of its multiplicity \(m_v\) and joining adjacent cliques
completely. The fractional chromatic number of this blow-up is
the minimum mass of a cover by independent sets of \(G_0\) with demands \(m_v\).
Indeed, projection adds the coverages of the labels at \(v\).
Conversely, remove excess coverage one vertex at a time and lift each
independent set by choosing a uniform label at every selected vertex.
This gives unit coverage of every job.

\begin{theorem}\label{thm:pure}
For every integer \(D\ge1\) there is a \(3\)-uniform multihypergraph
with \(\Delta(H)=F=D\), all nonzero multiplicities at least \(D/8\)
and at most four supports through any point, such that
\[
 \chi'_\ell(H)\ge\chi'(H)\ge D+\frac{\sqrt D}{2\,283\,120}-5.
\]
In particular \(\Delta_0\le9\).
\end{theorem}

Here we dispense with the Petersen copies. Instead we use more
coordinates than colors. A fractional coloring can allocate \(1/16\)
of a color to each coordinate. An integral coloring would have to
approximate the resulting sums over all subsets by integer coordinate
counts. The mean error of such an approximation is large enough to
force many holes.

\begin{proof}
For \(D<16\) a single support of multiplicity \(D\) suffices. For
\(D\ge16\) set \(q=16D\) and \(M=4^q\). Use only the equations
\eqref{eq:rows} and their variable supports. There are \(15M\) ports
and \((50\cdot15+5)M=755M\) designated points. For a node whose
own polarity is true on a fraction \(p\) of the coordinates set
\[
 m(p)=\lfloor Dp\rfloor\,
       \ind_{\{\lfloor Dp\rfloor\ge D/8\}}.
\]
With the ideal masses \(Dp\) each designated point has mass \(D\).
Deletion implies \(p<1/8+1/D\le3/16\), so its probability at any
fixed occurrence and node position is at most \(64/q\) by
\eqref{eq:variance}, using deviation \(1/16\). A deletion loses
at most \(3D/16\) and rounding down costs less than one. Thus
\[
 \E[Dp-m(p)]\le 1+12D/q\le2.
\]
The total deficit on designated points is at most
\(3\cdot34\cdot15\cdot2M=3060M\).

Choose a uniform coordinate and its prescribed nodes. For \(p>0\)
retain each selected node with probability \(m(p)/(Dp)\), choosing
a uniform job if retained. The result is a matching, and each extant
job has probability \(p\cdot m(p)/(Dp)\cdot1/m(p)=1/D\).
Negative nodes of \(X_\varnothing\) have multiplicity \(D\).
This proves the degree and fractional equalities. The largest row
has four ports, giving at most four supports through a point and
at most \(3(4-1)=9\) neighbors per support.

Consider a coloring with \(D+t\) colors. For each color with
\(\delta<1/24\) take \(g\) from Lemma~\ref{lem:test}, and for every
other color set \(g=0\). Examine only the port of \(\neg X_A\) in
the second row of \eqref{eq:rows}. For a color with \(h\) holes the
number of words at which this bit differs from \(1-g(A)\) is at most
\[
 \max\{9h+\delta M,24\delta M\}\le216h.
\]
For small \(\delta\), Lemma~\ref{lem:ports} costs at most \(9h\)
errors and~\eqref{eq:stable} costs at most \(\delta M\), since \(A\)
is uniform. Otherwise \(24\delta M\ge M\).

Let \(n_i\) count the colors decoded as coordinate \(i\), and \(n_0\)
those decoded as zero. Their predicted sum at this port is
\[
 Y(A)=n_0+\sum_{i=1}^q n_i\ind_{\{i\notin A\}} .
\]
The sum of the actual bits over the colors is exactly the port
multiplicity, since all its jobs have different colors.
The total number of holes is at most \((755t+3060)M\).
Average the sum of the absolute bit errors over the words and allow
also the mean loss of at most two at this particular node. We obtain
\begin{equation}\label{eq:upperdev}
 \E_A\bigl|Y(A)-D(1-|A|/q)\bigr|
 \le216(755t+3060)+2 .
\end{equation}

For a uniform \(A\), put \(\epsilon_i=1-2\ind_{\{i\in A\}}\).
These are independent fair signs. The difference in
\eqref{eq:upperdev} is a constant plus \(Z/2\), where
\(Z=\sum_i(n_i-D/q)\epsilon_i\). Its mean absolute value is at least
\(\E|Z|/2\), since \(Z\) and \(-Z\) have the same law and
\(|c+x|+|c-x|\ge2|x|\). By \(n_i^2\ge n_i\),
\[
 V=\E Z^2=\sum_{i=1}^q(n_i-D/q)^2
 \ge(1-2D/q)\sum_{i=1}^q n_i+D^2/q\ge D/16 .
\]
For any real coefficients \(a_i\) and \(Z=\sum_i a_i\epsilon_i\)
only even powers of each sign contribute, giving
\[
 \E Z^4=\sum_i a_i^4+6\sum_{i<j}a_i^2a_j^2
       =3V^2-2\sum_i a_i^4\le3V^2.
\]
H\"older's inequality applied to \(|Z|^{2/3}|Z|^{4/3}\) yields
\(V^3\le(\E|Z|)^2\E Z^4\). Thus
\begin{equation}\label{eq:moment}
 \tfrac12\E|Z|\ge\sqrt{V/12}\ge\sqrt{D/192}\ge\sqrt D/14.
\end{equation}
Combine \eqref{eq:upperdev} and \eqref{eq:moment}, using
\(216\cdot3060+2\le5\cdot216\cdot755\) and
\(14\cdot216\cdot755=2\,283\,120\).
\end{proof}

This rules out a uniform additive estimate \(F+O(\Delta_0)\) even
for ordinary coloring. Every surviving multiplicity is at least
\(D^{1-\gamma}\) once \(D^\gamma\ge8\). For \(|A|=q/2\) both signs
have multiplicity \(\lfloor D/2\rfloor\), so the same ball argument
as in Section~\ref{sec:split} applies for large \(D\).
The bound is sublinear. It leaves undecided whether an ordinary
excess linear in \(D\) is possible with all multiplicities at least
a fixed positive fraction of \(D\).

\section{Multiple lists on cubic bipartite expanders}\label{sec:cubic}

For a graph \(G\), let \(G[K_b]\) replace each vertex by a clique
of size \(b\), called a block, with complete joins along edges.
Write \(\chi_\ell^{(b)}(G)\) for the least \(a\) such that from
arbitrary lists of size \(a\) one can select \(b\) distinct colors
at each vertex, with disjoint selections at adjacent vertices.
Giving every member of a block the same list realizes this problem
on \(G[K_b]\). For fixed \(G\), Alon, Tuza and Voigt~\cite[Theorems~1.2 and 1.3]{atv}
identified the minimum of \(\chi_\ell^{(b)}(G)/b\) over positive
integers \(b\) with \(\chi_f(G)\). Here the graph grows with \(b\).

\begin{theorem}\label{thm:cubic}
For every integer \(b\ge1\) there is a simple cubic bipartite graph
\(G\) with \(35n\) vertices per shore for either choice
\(n=\binom{2b}{b}\) or \(n=600b\). Every set \(B\)
of at most half of either shore has
\(|N(B)|\ge(1+1/3780)|B|\), and
\[
 \chi_f(G[K_b])=\chi(G[K_b])=2b,\qquad
 \chi_\ell(G[K_b])\ge\chi_\ell^{(b)}(G)
                  \ge2b+\frac{\sqrt b}{36\,020}.
\]
For all sufficiently large \(b\), lists pairwise distinct within
each block can also force an excess of \(\Omega(\sqrt b)\).
The blow-up is the job conflict graph of a \(3\)-uniform
multihypergraph with \(D=2b\) and all multiplicities \(b\).
\end{theorem}
The two orders serve different purposes. Using every half-subset
makes the discrepancy argument transparent. Sampling complementary
pairs of half-subsets reduces the order to \(O(b)\), which is best
possible up to constants for a square-root excess in either list
model (Section~\ref{sec:sampling}).

If two adjacent vertices share a list of size \(2b\), their selections
must be complementary. On a connected bipartite graph carrying that
list this forces one common split between the shores. Extra colors
allow the split to vary. We use two connected graphs to control the
total variation from two reference splits, and test them on a
family of half-subsets of one palette. A large error on a single
subset could be absorbed locally. The mean error forces the bound.

\subsection{The graph and its expansion}

Take disjoint palettes \(U,V\) of size \(2b\) each, and fix
\(T\subseteq V\) of size \(b\). Take \(n\) cells indexed by \(j\in[n]\), labeled by \(b\)-subsets
\(S_j\) of \(U\), allowing repeated labels.
Use two networks, one for each palette, each consisting of one
\(34\)-cycle per cell as in Section~\ref{sec:ports}. Now the nodes
themselves are graph vertices, with positive nodes on the left and
negative nodes on the right. In each network put in the edges
\[
 P_{j,s}N_{\pi_s(j),\sigma(s)}
 \quad(1\le s\le16),\qquad
 \sigma(s)=
 \begin{cases} s+8 & (s\le8),\\ s-8 & (s>8),\end{cases}
\]
using Lemma~\ref{lem:escape}. Even when \(\pi_s(j)=j\) the new edge
differs from the cycle edges since \(\sigma(s)\) is neither \(s\)
nor \(s-1\). These edges use each nonzero index once on each side.

In each cell add two adjacent test vertices, one on each shore.
Join the left test vertex to both \(N_{j,0}\)'s and the right one
to both \(P_{j,0}\)'s. This gives a simple cubic bipartite graph,
with \(2\cdot17+1=35\) vertices per shore per cell.

For a set \(Q\) of at most \(35n\) vertices let \(a\) and \(p\) be
the numbers of full and partially occupied cells, and let \(e\) be
its edge boundary size. The cycles and the five test edges connect
each cell internally, so \(e\ge p\). Also \(a\le n/2\).
The first network sends at least \(a\) arcs out of the full cells.
At most \(16p\) go to partial cells, and every other such arc crosses
the boundary. Hence \(a\le e+16p\), and
\[
 |Q|\le70(a+p)\le1260e.
\]
For a set \(B\) of at most half of either shore, both \(B\cup N(B)\)
and its complement have at least \(|B|\) vertices, the latter
already on the shore of \(B\). Apply the bound to the smaller side
of this cut. All \(3|B|\) edges from \(B\) are internal, so its
boundary size is \(3(|N(B)|-|B|)\). This proves the stated expansion.

Two disjoint sets of \(b\) colors, one per shore, give an ordinary
coloring of the blow-up. The blocks at the ends of any edge form
a clique of size \(2b\), proving the fractional lower bound.
Taking the edges of \(G\) as ground points and the three edges at
each vertex as a support gives the claimed realization. Simplicity
makes the supports distinct, and each ground point lies in two
supports, each of multiplicity \(b\).

\subsection{The reference splits}

Give the two networks lists \(U\) and \(V\), respectively, and
both test vertices of cell \(j\) the list \(S_j\cup T\). Add the same
set of \(r\ge0\) fresh colors to every list. Suppose a \(b\)-fold
selection exists. In one network, for each color of its enlarged
palette the selected nodes form an independent set. Regard the
internal edges as links. Exactly \(r\) colors miss each link since
its two ends use disjoint \(b\)-sets.

For each color decode one bit by majority as in Lemma~\ref{lem:ports}.
That proof uses only the polarities at the ends of a permutation edge,
so the change of index by \(\sigma\) has no effect. Read both
index-zero nodes per cycle, predicting the decoded bit at the positive
one and its complement at the negative one. This doubles the error
bound to \(18h\) for a color missing \(h\) internal links. Summing
over the enlarged palette gives at most
\(18\cdot50nr=900nr\) errors per network.

For \(W\subseteq U\) let \(x(W)\) be the number of colors of \(W\)
decoded positive in the first network. Define \(y\) on \(V\)
similarly. Write \(e_j\) for the total errors in cell \(j\) across
both networks. The left test vertex sees both negative nodes, so
at most \(x(S_j)+y(T)+r+e_j\) colors are available there. At the
right test vertex the positive neighbors leave at most
\(2b-x(S_j)-y(T)+r+e_j\) available. Each bound must be at least \(b\).
Thus for a uniform cell \(j\)
\begin{equation}\label{eq:split}
 \E_j|x(S_j)+y(T)-b|\le r+\E_j e_j\le1801r .
\end{equation}
At each positive index-zero node of the first network between
\(b-r\) and \(b\) selected colors belong to \(U\). Comparing to the
prediction and averaging over the cells gives
\(|x(U)-b|\le901r\). If \(r>b/1802\) we already have
\(r\ge\sqrt b/36\,020\). Otherwise \(m=x(U)\) lies in
\([b/2,3b/2]\).

\subsection{The mean discrepancy}

Pair the elements of \(U\) uniformly at random, then independently
choose one member of each pair by a fair sign. By symmetry the
chosen set \(S\) is uniform. Let \(W\) count pairs with exactly
one decoded positive member. Conditional on the pairing,
\(x(S)-m/2\) has the law of half a sum of \(W\) independent fair
signs. Write \(Z=|x(S)-m/2|/\sqrt b\). The fourth-moment estimate
of Section~\ref{sec:pure} and \(W\le b\) give
\[
 \E Z\ge\frac{\E\sqrt W}{2\sqrt{3b}}
 \ge\frac{\E W}{2\sqrt3\,b}
 =\frac{m(2b-m)}{(2b-1)2\sqrt3\,b}
 \ge\frac{3}{16\sqrt3}>\frac1{10},
 \qquad \E Z^2=\frac{\E W}{4b}\le\frac14.
\]
Indeed each positive element has a negative partner with probability
\((2b-m)/(2b-1)\). The estimates hold for every positive set of
size \(m\in[b/2,3b/2]\).

For any offset \(d\), the mean of \(|x(S)+d|\) and
\(|x(U\setminus S)+d|\) is at least \(|x(S)-m/2|\). This suffices
for the family of all half-subsets. For the smaller family draw
\(300b\) independent uniform half-subsets and include their
complements as well. For a fixed positive set with \(b/2\le m\le3b/2\),
\(e^{-v}\le1-v+v^2/2\)
for \(v\ge0\) gives
\[
 \E e^{-Z/5}\le1-1/50+1/200\le e^{-3/200}.
\]
By Markov's inequality the probability that the sample mean of
\(Z\) is below \(1/20\) is at most
\(\exp((1/100-3/200)300b)=e^{-3b/2}\).
There are at most \(4^b\) such sets, and \(4^b e^{-3b/2}<1\).
Fix a successful sample before constructing the lists. Complementary
pairs handle every offset simultaneously, so the choice works even
for a split determined by the coloring.

For either family \(\E_j|x(S_j)+y(T)-b|\ge\sqrt b/20\).
By~\eqref{eq:split} a selection requires
\(r\ge\sqrt b/36\,020\). Thus every nonnegative integer \(r\)
below this threshold gives a failing assignment of size \(2b+r\).
Lists smaller than \(2b\) already fail on a single edge with identical
lists.

For lists distinct within a block, begin with the failing assignment
for \(r=\lfloor\sqrt b/40\,000\rfloor\). In each block delete one
different entry for each of the \(b\) copies. Any coloring would
still color the longer lists. The remaining excess \(r-1\) is
\(\Omega(\sqrt b)\) as \(b\to\infty\), completing the proof of
Theorem~\ref{thm:cubic}.

\section{Upper bounds for lists}\label{sec:sampling}

\subsection{Bipartite graphs}

A random division of the palette between the shores gives an error
of order \(\sqrt{b\log b}\) by a union bound when there are \(O(b)\)
blocks. We remove the logarithm even if all lists in a block differ.
The point is that Hall's theorem only requires accurate balance
\emph{on average} in each block. Individual lists can tolerate an
error proportional to their length.

\begin{proposition}\label{prop:disc}
There is an absolute constant \(K\) such that for every bipartite
graph \(G\) on \(N\ge1\) vertices and every integer \(b\ge1\),
\[
 \chi_\ell(G[K_b])\le 2b+K\sqrt N .
\]
In either list model, if only \(L\) distinct lists occur, lists of
size at least \(2b+K\sqrt{\min\{L,N\}}\) suffice.
\end{proposition}

\begin{proof}
We will split the palette for \(n\) blocks of \(b\) lists each so
that in every block \emph{either} side of the split permits distinct
representatives. Once proved, take \(n=N\) and assign opposite signs
to the two shores. Alternatively, take \(n=L\) and make one block
of \(b\) identical lists for each distinct list. Each sign then
supplies at least \(b\) entries to every original list, so we can
choose greedily in every original block.

Trim the lists to \(k=\lceil 2b+C\sqrt n\rceil\) for a sufficiently
large absolute \(C\). Write \(v_{ij}\) for the incidence vector of
list \(j\) in block \(i\), with one coordinate per color, and set
\(w_i=b^{-1}\sum_{j=1}^b v_{ij}\). We seek signs \(\sigma\) satisfying
\begin{equation}\label{eq:balance}
 |\langle w_i,\sigma\rangle|\le k-2b,\qquad
 |\langle v_{ij},\sigma\rangle|\le k/3.
\end{equation}
Fix either sign in a block. The mean size of the resulting lists
is at least \(b\), and all sizes lie in \([k/3,2k/3]\).
If \(s\) lists have union of size less than \(s\), their sizes are
all less than \(s\). Every other size is less than \(2s\), since
the largest is at most twice the smallest. The total is then less
than
\[
 s^2+2s(b-s)=b^2-(b-s)^2\le b^2,
\]
a contradiction. This proves Hall's condition for either sign.

To obtain~\eqref{eq:balance} we use the partial coloring lemma
of Lovett and Meka~\cite{lm} in the form of
\cite[Theorem~4.1]{flat}, following the discrepancy method
of Spencer~\cite{spencer}. Given a starting vector in \([-1,1]^d\),
rows \(v\in\mathbb R^d\) and thresholds \(c_v\ge0\) with
\(\sum_v\exp(-c_v^2/16)\le d/16\), we may move inside the cube
to a point with at least half the coordinates equal to signs,
changing each row sum by at most \(c_v\|v\|_2\).

Start at zero. At each step restrict the rows to the \(d>0\)
coordinates still strictly between the bounds, and fix all new
signs permanently.
Use thresholds
\[
 4\sqrt{\max\{0,\log(32n/d)\}}\quad\text{for block averages},
 \qquad 4\sqrt{\log(32nb)}\quad\text{for lists}.
\]
The two contributions to the exponential sum are at most \(d/32\)
and \(1/32\), respectively. Each step at least halves \(d\).

The averages incur no error while \(d\ge32n\), and their restricted
norms are at most \(\sqrt d\). For each \(h\ge0\) there is at most one
step with \(32n/2^{h+1}<d\le32n/2^h\). Thus the total error per
average is at most
\[
 4\sqrt{32n\log 2}\sum_{h\ge0}2^{-h/2}\sqrt{h+1}=O(\sqrt n).
\]
For individual lists the norms are at most \(\sqrt k\) and there
are at most \(1+\log_2(nbk)\) steps. Since \(n\le k^2\) and \(b\le k\),
the error per list is \(O(\sqrt k(\log k)^{3/2})=o(k)\).
Choose \(C\ge1\) to dominate the first constant and to make
the second bound at most \(k/3\) for all \(k\ge C\). This proves
\eqref{eq:balance}. Taking \(K=C+1\) absorbs the ceiling.
\end{proof}

For comparison, Keszegh and Zhu~\cite{kz} bound the choice number
of general lexicographic products in terms of the maximum degree
of the first graph and the order and choice number of the second.
Here the leading term \(2b\) comes from the two shores.

\subsection{Arbitrary support graphs}

We return to the weighted blow-ups of Section~\ref{sec:pure}.
Sampling one independent set per color gives a bound that can be
useful even when the number of blocks grows faster than any polynomial.

\begin{proposition}\label{prop:sample}
For a support graph with at least one vertex let the block sizes satisfy \(m_v\ge m_*>0\) and let \(F\) be the
fractional chromatic number of the blow-up. Fix \(0<\eta\le1\),
assume every initial list has size at least
\(k=\lceil(1+\eta)F\rceil\), and trim each list to \(k\) entries.
If \(J\) is the number of distinct pairs consisting of a support
vertex and a trimmed list occurring in its block, a list coloring
exists whenever
\begin{equation}\label{eq:sample}
 J\exp(-\eta^2m_*/4)<1 .
\end{equation}
\end{proposition}

\begin{proof}
Independently for each color name draw an independent set from an
exact fractional demand cover divided by \(F\). For a fixed pair
\((v,L)\) the number \(X\) of eligible colors of \(L\) is binomial
with mean \(\mu=km_v/F\ge(1+\eta)m_v\). For
\(t=(\mu-m_v)/\mu\), Markov's inequality applied to \(e^{-tX}\),
then \(1+x\le e^x\) and \(e^{-t}\le1-t+t^2/2\), give
\[
 \Pr[X<m_v]\le\exp\bigl(tm_v+\mu(e^{-t}-1)\bigr)
 \le\exp\left(-\frac{(\mu-m_v)^2}{2\mu}\right)
 \le\exp(-\eta^2m_*/4).
\]
The last inequality uses \((\mu-m_v)^2/\mu\ge\eta^2m_v/(1+\eta)\).
By \eqref{eq:sample} the union bound allows every pair to succeed.
Greedy distinct choices within each block now suffice since every
copy has at least \(m_v\) eligible colors. Adjacent blocks have no
common eligible color.
\end{proof}

For a bipartite support graph with an edge and uniform demand \(b\),
choose a uniform random shore for each color. Write \(J_0\) for
the number of different pairs of a shore and an initial list. Trim
identical lists alike. Eligibility events coincide for the same
shore and trimmed list, so we can replace \(J\) in~\eqref{eq:sample}
by the number \(J_{\rm sh}\le J_0\) of such pairs.
When \(\log J_0=o(b)\), take \(\eta=3\sqrt{(1+\log J_0)/b}\).
Then \(\eta\le1\) eventually, and lists of size at least
\(\lceil2(1+\eta)b\rceil=2b+o(b)\) suffice in both models.

The choice of optimal cover matters. For \(N\) disjoint edges and
one common list of size \(k\ge2b\), choose an end independently on
each edge for each color. The probability that at least one of
\(N\) designated ends, one per edge, is never chosen is
\(1-(1-2^{-k})^N\), tending to one at fixed \(k\). Sampling a
whole shore instead makes success independent of \(N\).
In a connected bipartite graph with an edge, every edge is tight
in an exact cover of mass \(2b\) with uniform demand \(b\).
A sample must then select exactly one end of every edge almost surely,
hence a whole shore.

For a nonempty triple system \(F\le3D\) by greedy coloring, as a job meets at most
\(3(D-1)\) others. Suppose \(m_*\ge D^{1-\gamma}\) and that the
logarithm of the number of initial block--list pairs is at most \(D^\beta\), with \(0<\gamma<1\) and
\(0\le\beta<1-\gamma\). For large \(D\) take
\(\eta=3D^{-(1-\gamma-\beta)/2}\). Trimming identical lists alike gives
\(\log J\le D^\beta\). As \(\eta^2m_*/4\ge9D^\beta/4\), lists
of size at least \(F+9D^{(1+\gamma+\beta)/2}+1\) suffice.

For the cubic expanders of Theorem~\ref{thm:cubic} with \(n=600b\),
Proposition~\ref{prop:disc} and the lower bound give
\[
 \chi_\ell^{(b)}(G)-2b=\Theta(\sqrt b),\qquad
 \chi_\ell(G[K_b])-2b=\Theta(\sqrt b).
\]
Thus a square-root excess already occurs on \(O(b)\) vertices,
and neither list model admits such an excess on \(o(b)\) vertices
of a bipartite base graph. For cubic bipartite graphs of
unrestricted order these bounds do not decide whether the excess
is uniformly \(o(b)\).

\section*{Verification}

All the general bounds above have proofs independent of computation.
The Lean~4 supplement proves the following bounds
for the same constructions, with its own choices of permutations.
\begin{itemize}
\item Theorem~\ref{thm:main} and Corollary~\ref{cor:all} with excess
\(D/247\,737\,603\), and the failure of both asymptotic comparisons
with \(F\) for each \(k\ge3\).
\item Theorem~\ref{thm:split} with excess \(D/247\,737\,603-97\)
and parts (i) and (ii), including the \(D+2\) list bound.
\end{itemize}
The four results in \path{KahnDisproof/Main.lean} concern
finite labeled systems. The fractional conclusions include both a
cover and optimality. The list conclusions quantify over lists of
natural numbers, sufficient by relabeling a finite palette.
\path{KahnDisproof/Audit.lean} expands the statements into finite
sets, functions and real sums. The proofs use the standard Lean
axioms of propositional extensionality, choice and quotient soundness.
No extra combinatorial hypotheses are passed to these results.

The improved constants, equality and replication arguments, part (iii) of
Theorem~\ref{thm:split}, and Sections~\ref{sec:cap}--\ref{sec:sampling}
are proved on paper. The Python checks include an explicit double
cover at \(q=2\), small Boolean and graph instances, and tests of
the replacement arrays. They do not enumerate arbitrary colorings
of the construction. The supplement identifies the exact statements
and the finite tests.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript drafting.

\end{document}